\documentclass[11pt]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage[nameinlink,capitalize]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\T}{\mathbb{T}}

\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\pair}[2]{\langle #1, #2 \rangle}
\DeclareMathOperator{\conv}{conv}

\begin{document}

\title[Extension of Fr\'echet differentiable norms]{Extension of Fr\'echet differentiable norms from closed subspaces}

\author{Nischal Bhattarai}
\address{Department of Mathematics, Texas A\&M University, College Station, TX 77843-3368, USA}
\email{nbhattarai@tamu.edu}

\date{December 21, 2026}


\begin{abstract}
Let $X$ be a Banach space whose dual $X^*$ admits an equivalent dual locally uniformly rotund norm (for example, $X$ reflexive or $X^*$ separable). We prove that every equivalent Fr\'echet differentiable norm on a closed subspace $Y \subset X$ extends to an equivalent Fr\'echet differentiable norm on $X$. No complementation assumption on $Y$ is needed. In particular, this answers in the affirmative the smooth norm extension problem for spaces with separable dual and for separable or non-separable reflexive spaces.
\end{abstract}

\maketitle

\section{Introduction}

Let $X$ be a Banach space and let $Y \subset X$ be a closed subspace equipped with an equivalent Fr\'echet differentiable norm $\abs{\cdot}$. A natural question in the geometry of Banach spaces is whether $\abs{\cdot}$ extends to an equivalent Fr\'echet differentiable norm $N$ on the whole space $X$. When $Y$ is complemented in $X$, this is straightforward; without complementation, however, smooth extension problems are considerably more delicate. In particular, for spaces with separable dual $X^*$, the problem of extending an equivalent Fr\'echet differentiable norm from a closed subspace appears in the survey of Fabian, Montesinos, and Zizler~\cite[Section~8.1, item~(g)]{FMZ06}.

In this note we resolve this problem affirmatively under the hypothesis that $X^*$ admits an equivalent dual locally uniformly rotund (LUR) norm. Throughout, spaces are real unless stated otherwise (see \cref{rem:complex} for the complex case), and a norm is called \emph{Fr\'echet differentiable} if it is Fr\'echet differentiable at every non-zero point. Our main result is the following theorem.

\begin{theorem}\label{thm:main}
Let $X$ be a Banach space such that $X^*$ admits an equivalent dual LUR norm. Let $Y \subset X$ be a closed subspace, and let $\abs{\cdot}$ be an equivalent Fr\'echet differentiable norm on $Y$. Then there exists an equivalent Fr\'echet differentiable norm $N$ on $X$ such that
\[
    N(y) = \abs{y} \quad \text{for all } y \in Y.
\]
\end{theorem}

As an immediate consequence, we obtain the extension property in two standard classes of Banach spaces, including the separable reflexive case.

\begin{corollary}\label{cor:reflexive-separable}
The conclusion of \cref{thm:main} holds for every closed subspace $Y$ of $X$ when $X$ is reflexive (separable or not), and when $X^*$ is separable.
\end{corollary}

\begin{proof}
We verify that $X^*$ admits an equivalent dual LUR norm in both cases.

\begin{itemize}
    \item If $X^*$ is separable, then $X^*$ admits an equivalent dual LUR norm by Kadec's renorming theorem (see~\cite{DGZ93}).
    \item If $X$ is reflexive, then $X^*$ is reflexive, hence admits an equivalent LUR norm by Troyanski's theorem~\cite{Tro71}. Since $X$ is reflexive, every equivalent norm on $X^*$ is a dual norm.
\end{itemize}
Applying \cref{thm:main} yields the result.
\end{proof}

\subsection*{Idea of the proof}
Two distinct obstacles must be separated. First, at points of $Y \setminus \{0\}$, the extended norm must be Fr\'echet differentiable not only along $Y$, but also in directions transversal to $Y$. We achieve this by choosing a continuous, odd, non-linear Bartle--Graves lifting $\sigma$ of the duality map $J$ of $(Y, \abs{\cdot})$ and defining a seminorm $p$ as the upper envelope of $\sigma(Jv)$ over the unit sphere $S_Y$. Combining $p$ with a quotient seminorm $d$ coming from a Fr\'echet differentiable norm on $X/Y$ produces an initial extension $N_1 = (p^2 + d^2)^{1/2}$ that is Fr\'echet differentiable at every point of $Y \setminus \{0\}$.

Second, the norm $N_1$ need not be differentiable off $Y$. Any single global smoothing of $N_1$ alters its values on $Y$. To smooth $N_1$ on $X \setminus Y$ without disturbing either its values or its differentiability on $Y$, we approximate $N_1$ by a sequence of Fr\'echet differentiable norms $h_n$ with errors tending to $0$, add weighted multiples of $d^2$ to form norms $f_n = (h_n^2 + c_n d^2)^{1/2}$, and define the unit ball $B$ of $N$ via an infinite sum of convex penalty functions $\sum_{n \ge 1} \varphi_n(f_n(x)) \le 1$. Because $c_n$ decreases and the penalty parameters $\delta_n$ decay faster than $c_m - c_n$, near any point $x_0 \in X \setminus Y$ only finitely many terms in the series are active. The implicit function theorem then shows that $N$ is $C^1$ on $X \setminus Y$, while a majorization by $U = (N_1^2 + c_1 d^2)^{1/2}$ preserves both the values and the Fr\'echet differentiability on $Y \setminus \{0\}$.

\subsection*{Organization of the paper}
In \cref{sec:prelim}, we fix notation and record the three standard tools used in the proof: \v{S}mulyan's criterion, the Bartle--Graves selection theorem, and a convex sandwich lemma for Fr\'echet differentiability. In \cref{sec:initial}, we construct the initial extension $N_1$ and verify its differentiability at points of $Y \setminus \{0\}$. In \cref{sec:smoothing}, we construct the approximating family $(f_n)$, define the final norm $N$, prove its $C^1$ regularity on $X \setminus Y$, and complete the proof of \cref{thm:main}. Finally, \cref{sec:remarks} collects several remarks on the dual formulation, known obstructions, extensions with LUR dual norms, complex scalars, and the scope of our hypotheses.

\section{Preliminaries and Notation}\label{sec:prelim}

Throughout the paper, $X$ denotes a real Banach space equipped with a fixed original norm $\norm{\cdot}$, and $\norm{\cdot}$ also denotes the corresponding dual norm on $X^*$. For a closed subspace $Y \subset X$ equipped with an equivalent norm $\abs{\cdot}$, we write $\abs{\cdot}_{Y^*}$ for the dual norm on $Y^*$, and we denote the unit spheres of $(Y, \abs{\cdot})$ and $(Y^*, \abs{\cdot}_{Y^*})$ by
\[
    S_Y = \{ y \in Y : \abs{y} = 1 \}, \qquad S_{Y^*} = \{ f \in Y^* : \abs{f}_{Y^*} = 1 \}.
\]
The duality pairing between a Banach space and its dual is written $\pair{\cdot}{\cdot}$.

Recall that a norm on a Banach space $E$ is \emph{Fr\'echet differentiable} (meaning Fr\'echet differentiable at every point of $E \setminus \{0\}$) if and only if it is $C^1$ on $E \setminus \{0\}$ (see, for instance,~\cite[Chapter~I]{DGZ93}). Moreover, a norm $\norm{\cdot}_*$ on a dual space $E^*$ is a \emph{dual norm} (that is, the dual of an equivalent norm on $E$) if and only if it is weak$^*$-lower semicontinuous, or equivalently, if its closed unit ball is weak$^*$-closed. A norm $\norm{\cdot}_E$ on $E$ is \emph{locally uniformly rotund} (LUR) if $\norm{x_n - x}_E \to 0$ whenever $x, x_n \in E$ satisfy $\norm{x}_E = \norm{x_n}_E = 1$ and $\norm{x + x_n}_E \to 2$.

We rely on three standard facts, which we state here for convenience.

\begin{proposition}[\v{S}mulyan's criterion]\label{prop:smulyan}
Let $E$ be a Banach space with an equivalent norm $\norm{\cdot}_E$ and unit sphere $S_E$.
\begin{enumerate}
    \item[\textup{(1)}] $\norm{\cdot}_E$ is Fr\'echet differentiable at $y \in S_E$ with derivative $J(y) \in S_{E^*}$ if and only if $f_n \to J(y)$ in norm whenever $(f_n) \subset S_{E^*}$ satisfies $\pair{f_n}{y} \to 1$.
    \item[\textup{(2)}] If a dual norm on $E^*$ is LUR, then its predual norm on $E$ is Fr\'echet differentiable on $E \setminus \{0\}$.
\end{enumerate}
\end{proposition}

\begin{proposition}[Bartle--Graves selection]\label{prop:bartle-graves}
Let $R : X^* \to Y^*$ be the bounded linear restriction map $R(F) = F|_Y$. There exist a norm-continuous right inverse $\tau : Y^* \to X^*$ (so that $\tau(f)|_Y = f$ for all $f \in Y^*$) and a constant $M > 0$ such that
\[
    \norm{\tau(f)} \le M \abs{f}_{Y^*} \quad \text{for all } f \in Y^*.
\]
\end{proposition}

\begin{lemma}[Convex sandwich criterion]\label{lem:convex-sandwich}
Let $g : X \to \R$ be a convex continuous function.
\begin{enumerate}
    \item[\textup{(1)}] $g$ is Fr\'echet differentiable at $x \in X$ if and only if
    \[
        g(x+h) + g(x-h) - 2g(x) = o(\norm{h}) \quad \text{as } h \to 0.
    \]
    \item[\textup{(2)}] If $u : X \to \R$ is Fr\'echet differentiable at $x$, $g \le u$ on $X$, and $g(x) = u(x)$, then $g$ is Fr\'echet differentiable at $x$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part~(1) is standard (see~\cite[Lemma~I.1.3]{DGZ93}). For part~(2), the convexity of $g$ together with $g \le u$ and $g(x) = u(x)$ gives
\begin{align*}
    0
    &\le g(x+h) + g(x-h) - 2g(x) \\
    &\le u(x+h) + u(x-h) - 2u(x) \\
    &= o(\norm{h}) \qquad\qquad\qquad \text{(since $u$ is Fr\'echet differentiable at $x$)}.
\end{align*}
By part~(1), $g$ is Fr\'echet differentiable at $x$.
\end{proof}

\section{An Initial Extension Differentiable on $Y$}\label{sec:initial}

In this section we construct an equivalent norm $N_1$ on $X$ that extends $\abs{\cdot}$ and is Fr\'echet differentiable at every point of $Y \setminus \{0\}$.

Let $\tau : Y^* \to X^*$ be the continuous right inverse of $R : X^* \to Y^*$ given by \cref{prop:bartle-graves}, and define
\[
    \sigma(f) = \frac{1}{2}\big(\tau(f) - \tau(-f)\big) \qquad (f \in Y^*).
\]
Then $\sigma : Y^* \to X^*$ is norm-continuous and odd ($\sigma(-f) = -\sigma(f)$), satisfies $\sigma(f)|_Y = f$ for all $f \in Y^*$, and is bounded on $S_{Y^*}$: indeed, there exists $M' > 0$ such that
\[
    \norm{\sigma(f)} \le M \abs{f}_{Y^*} = M' \quad \text{for all } f \in S_{Y^*}
\]
(here $M' = M$). Let $J : S_Y \to S_{Y^*}$ be the Fr\'echet derivative of $\abs{\cdot}$. Because $\abs{\cdot}$ is a norm, for every $v \in S_Y$ we have $\pair{Jv}{v} = 1$, $\abs{Jv}_{Y^*} = 1$, and $J(-v) = -J(v)$. Define
\[
    p(x) = \sup_{v \in S_Y} \pair{\sigma(Jv)}{x} \qquad (x \in X).
\]

\begin{lemma}\label{lem:p-properties}
The function $p$ is a continuous seminorm on $X$ satisfying $p(x) \le M'\norm{x}$ for all $x \in X$ and $p(y) = \abs{y}$ for all $y \in Y$.
\end{lemma}

\begin{proof}
As a pointwise supremum of bounded linear functionals, $p$ is subadditive and positively homogeneous. Since $J$ and $\sigma$ are odd, $\sigma(J(-v)) = -\sigma(Jv)$, which gives
\[
    p(-x) = \sup_{v \in S_Y} \pair{\sigma(Jv)}{-x} = \sup_{v \in S_Y} \pair{\sigma(J(-v))}{x} = p(x).
\]
Hence $p$ is symmetric, and in particular $2p(x) = p(x) + p(-x) \ge p(0) = 0$. Moreover, since $\norm{\sigma(Jv)} \le M'$ for every $v \in S_Y$, we have $p(x) \le M'\norm{x}$ for all $x \in X$. Thus $p$ is a continuous seminorm on $X$.

Now let $y \in S_Y$. Because $\sigma(Jv)|_Y = Jv$, we have
\[
    \pair{\sigma(Jv)}{y} = \pair{Jv}{y} \le \abs{Jv}_{Y^*}\abs{y} = 1
\]
for every $v \in S_Y$, with equality at $v = y$. Thus $p(y) = 1 = \abs{y}$ for $y \in S_Y$, and positive homogeneity gives $p(y) = \abs{y}$ for all $y \in Y$.
\end{proof}

\begin{lemma}\label{lem:p-frechet}
As a function on $X$, the seminorm $p$ is Fr\'echet differentiable at every point of $Y \setminus \{0\}$.
\end{lemma}

\begin{proof}
By positive homogeneity of $p$, it suffices to consider $y \in S_Y$. Let $h \in X \setminus \{0\}$ with $h \to 0$. By the definition of $p(y+h)$, we may choose $v_h \in S_Y$ such that
\begin{equation}\label{eq:vh-choice}
    \pair{\sigma(Jv_h)}{y + h} \ge p(y+h) - \norm{h}^2.
\end{equation}
By \cref{lem:p-properties}, we have $p(y+h) \ge p(y) - p(-h) \ge 1 - M'\norm{h}$. Moreover, $\sigma(Jv_h)|_Y = Jv_h$ and $\norm{\sigma(Jv_h)} \le M'$, so \eqref{eq:vh-choice} yields
\begin{align*}
    1 \ge \pair{Jv_h}{y}
    &= \pair{\sigma(Jv_h)}{y+h} - \pair{\sigma(Jv_h)}{h} \\
    &\ge p(y+h) - \norm{h}^2 - M'\norm{h} \\
    &\ge 1 - 2M'\norm{h} - \norm{h}^2.
\end{align*}
In particular, $\pair{Jv_h}{y} \to 1$ as $h \to 0$.

For any sequence $h_k \to 0$ in $X \setminus \{0\}$, we have $\pair{Jv_{h_k}}{y} \to 1$, so \cref{prop:smulyan}\,(1) implies $Jv_{h_k} \to Jy$ in norm in $Y^*$. Hence $Jv_h \to Jy$ in norm as $h \to 0$, and by norm-continuity of $\sigma$ we obtain
\[
    \norm{\sigma(Jv_h) - \sigma(Jy)} \to 0 \quad \text{as } h \to 0.
\]
Using \eqref{eq:vh-choice} together with the definition of $p$ at $v = y$, we deduce
\begin{align*}
    1 + \pair{\sigma(Jy)}{h}
    &= \pair{\sigma(Jy)}{y+h} \\
    &\le p(y+h) \\
    &\le \pair{Jv_h}{y} + \pair{\sigma(Jv_h)}{h} + \norm{h}^2 && \text{(by \eqref{eq:vh-choice})} \\
    &\le 1 + \pair{\sigma(Jy)}{h} + \norm{\sigma(Jv_h) - \sigma(Jy)}\norm{h} + \norm{h}^2 \\
    &= 1 + \pair{\sigma(Jy)}{h} + o(\norm{h}).
\end{align*}
Since $p(y) = 1$, this shows that $p$ is Fr\'echet differentiable at $y$ with derivative $\sigma(Jy) \in X^*$.
\end{proof}

Next, let $\abs{\cdot}_*$ be an equivalent dual LUR norm on $X^*$.

\begin{lemma}\label{lem:quotient-distance}
There exists an equivalent Fr\'echet differentiable norm $D$ on $X/Y$. Setting $d(x) = D(x + Y)$, the function $d$ is a continuous seminorm on $X$ with kernel $Y$ that is $C^1$ on $X \setminus Y$. Furthermore, $d^2$ is $C^1$ on all of $X$, with derivative $0$ at every point of $Y$.
\end{lemma}

\begin{proof}
Identify $(X/Y)^*$ canonically with $Y^\perp \subset X^*$. The weak$^*$ topology $\sigma((X/Y)^*, X/Y)$ on $Y^\perp$ coincides with the subspace topology inherited from $\sigma(X^*, X)$. Since $\abs{\cdot}_*$ is weak$^*$-lower semicontinuous on $X^*$, its restriction to $Y^\perp$ is weak$^*$-lower semicontinuous on $(X/Y)^*$, and is therefore a dual norm on $(X/Y)^*$. Since $\abs{\cdot}_*$ is LUR on $X^*$, its restriction to $Y^\perp$ is also LUR. By \cref{prop:smulyan}\,(2), its predual norm $D$ on $X/Y$ is an equivalent Fr\'echet differentiable norm on $X/Y$, hence $C^1$ on $(X/Y) \setminus \{0\}$.

Let $q : X \to X/Y$ be the quotient map, and set $d = D \circ q$. Because $q$ is bounded and linear with kernel $Y$, $d$ is a continuous seminorm on $X$ with kernel $Y$ (so $d \le C'\norm{\cdot}$ for some $C' > 0$), and $d$ is $C^1$ on $X \setminus Y$.

It remains to verify that $d^2$ is $C^1$ on $X$ with $(d^2)'(y) = 0$ for $y \in Y$. On $X \setminus Y$, $d^2$ is $C^1$ with derivative $(d^2)'(x) = 2d(x)d'(x)$. For $y \in Y$ and $h \in X$, we have
\[
    0 \le d(y+h)^2 - d(y)^2 = d(h)^2 \le (C')^2 \norm{h}^2 = o(\norm{h}),
\]
so $d^2$ is Fr\'echet differentiable at $y$ with $(d^2)'(y) = 0$. Finally, since $d(x+h) - d(x) \le d(h) \le C'\norm{h}$, we have $\norm{d'(x)} \le C'$ for all $x \in X \setminus Y$. Consequently, as $x \to y \in Y$,
\[
    \norm{(d^2)'(x)} \le 2C' d(x) \to 2C' d(y) = 0,
\]
which proves that $(d^2)'$ is continuous on all of $X$.
\end{proof}

We now combine $p$ and $d$ to define
\[
    N_1(x) = \big(p(x)^2 + d(x)^2\big)^{1/2} \qquad (x \in X).
\]

\begin{proposition}\label{prop:N1}
The functional $N_1$ is an equivalent norm on $X$ satisfying $N_1(y) = \abs{y}$ for all $y \in Y$.
\end{proposition}

\begin{proof}
Since $p$ and $d$ are continuous seminorms on $X$ and $(u, v) \mapsto (u^2 + v^2)^{1/2}$ is the Euclidean norm on $\R^2$, $N_1$ is a continuous seminorm on $X$ satisfying $N_1 \le ((M')^2 + (C')^2)^{1/2}\norm{\cdot}$. For $y \in Y$, we have $d(y) = 0$ and $p(y) = \abs{y}$, so $N_1(y) = \abs{y}$.

To prove the lower bound, suppose $N_1(x) \le 1$. Then $d(x) = D(x+Y) \le 1$. Since $D$ is an equivalent norm on $X/Y$, the quotient norm $\norm{x+Y}_{X/Y}$ is bounded by a constant $C_0$, so there exists $y \in Y$ with $\norm{x - y} \le C := C_0 + 1$. By \cref{lem:p-properties},
\[
    \abs{y} = p(y) \le p(x) + p(x-y) \le 1 + M'\norm{x-y} \le 1 + M'C.
\]
Since $\abs{\cdot}$ is an equivalent norm on $Y$, there is a constant $K > 0$ such that $\norm{y} \le K\abs{y}$. Thus
\[
    \norm{x} \le \norm{y} + \norm{x-y} \le K(1 + M'C) + C.
\]
Hence the unit ball of $N_1$ is bounded, so $N_1$ is an equivalent norm on $X$.
\end{proof}

\section{Smooth Extension off $Y$ and Proof of Theorem~\ref{thm:main}}\label{sec:smoothing}

We now smooth $N_1$ on $X \setminus Y$ without altering its values or losing Fr\'echet differentiability on $Y$.

For each integer $n \ge 1$, set
\[
    c_n = 1 + 2^{-n}, \qquad \delta_n = 4^{-n}.
\]

\begin{lemma}\label{lem:approx-norms}
For each $n \ge 1$, there exists an equivalent Fr\'echet differentiable norm $h_n$ on $X$ satisfying
\begin{equation}\label{eq:hn-bounds}
    (1 + \delta_n)^{-1} N_1 \le h_n \le N_1.
\end{equation}
Define
\[
    f_n = \big(h_n^2 + c_n d^2\big)^{1/2}, \qquad U = \big(N_1^2 + c_1 d^2\big)^{1/2} = \big(p^2 + (1+c_1)d^2\big)^{1/2}.
\]
Then:
\begin{enumerate}
    \item[\textup{(1)}] Each $f_n$ is an equivalent norm on $X$ that is $C^1$ on $X \setminus \{0\}$, and $f_n \le U$ for all $n \ge 1$.
    \item[\textup{(2)}] $U$ is Fr\'echet differentiable at every point of $Y \setminus \{0\}$, and $U(y) = \abs{y}$ for all $y \in Y$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $N_1^*$ be the dual norm of $N_1$ on $X^*$. Since $\abs{\cdot}_*$ and $N_1^*$ are equivalent norms on $X^*$, there exists $A > 0$ such that $\abs{\cdot}_* \le A N_1^*$. Choose $\eta_n > 0$ small enough that $\eta_n A^2 \le 2\delta_n + \delta_n^2$, and define a norm $\norm{\cdot}_n^*$ on $X^*$ by
\[
    \norm{f}_n^* = \big(N_1^*(f)^2 + \eta_n \abs{f}_*^2\big)^{1/2} \qquad (f \in X^*).
\]
Then $N_1^* \le \norm{\cdot}_n^* \le (1 + \delta_n) N_1^*$.

We check that $\norm{\cdot}_n^*$ is a dual LUR norm on $X^*$. First, both $N_1^*$ and $\abs{\cdot}_*$ are weak$^*$-lower semicontinuous, so $\norm{\cdot}_n^*$ is weak$^*$-lower semicontinuous and hence a dual norm. Second, suppose $f, f_k \in X^*$ satisfy $\norm{f}_n^* = \norm{f_k}_n^* = 1$ and $\norm{f + f_k}_n^* \to 2$. Then
\[
    2\big(\norm{f}_n^*\big)^2 + 2\big(\norm{f_k}_n^*\big)^2 - \big(\norm{f + f_k}_n^*\big)^2 \to 0,
\]
which expands as
\[
    \Big[ 2N_1^*(f)^2 + 2N_1^*(f_k)^2 - N_1^*(f+f_k)^2 \Big]
    + \eta_n \Big[ 2\abs{f}_*^2 + 2\abs{f_k}_*^2 - \abs{f+f_k}_*^2 \Big] \to 0.
\]
By the triangle inequality, $N_1^*(f+f_k)^2 \le \big(N_1^*(f) + N_1^*(f_k)\big)^2 \le 2N_1^*(f)^2 + 2N_1^*(f_k)^2$, so the first bracket is non-negative, and similarly the second bracket is non-negative. Thus
\[
    0 \le \big(\abs{f}_* - \abs{f_k}_*\big)^2 \le 2\abs{f}_*^2 + 2\abs{f_k}_*^2 - \abs{f+f_k}_*^2 \to 0,
\]
which implies $\abs{f_k}_* \to \abs{f}_*$ and $\abs{f + f_k}_* \to 2\abs{f}_*$. Since $\abs{\cdot}_*$ is LUR and $\abs{f}_* > 0$, it follows that $f_k \to f$ in norm. Hence $\norm{\cdot}_n^*$ is LUR.

By \cref{prop:smulyan}\,(2), the predual norm $h_n$ of $\norm{\cdot}_n^*$ on $X$ is Fr\'echet differentiable on $X \setminus \{0\}$ (hence $C^1$ on $X \setminus \{0\}$). Dualizing $N_1^* \le \norm{\cdot}_n^* \le (1 + \delta_n) N_1^*$ reverses the inequalities and yields~\eqref{eq:hn-bounds}.

For~(1), since $h_n$ is an equivalent norm and $d \le N_1$ is a continuous seminorm, $f_n$ is an equivalent norm on $X$. Because $h_n^2$ is $C^1$ on $X \setminus \{0\}$ and $d^2$ is $C^1$ on $X$ by \cref{lem:quotient-distance}, the sum $h_n^2 + c_n d^2$ is $C^1$ and strictly positive on $X \setminus \{0\}$, so $f_n$ is $C^1$ on $X \setminus \{0\}$. Moreover, since $h_n \le N_1$ and $c_n \le c_1$ for all $n \ge 1$, we have $f_n \le U$.

For~(2), notice that $U = \big(p^2 + (1+c_1)d^2\big)^{1/2}$ because $N_1^2 = p^2 + d^2$. At any $y \in Y \setminus \{0\}$, $p$ is Fr\'echet differentiable by \cref{lem:p-frechet} and $d^2$ is $C^1$ by \cref{lem:quotient-distance}, while $p(y)^2 + (1+c_1)d(y)^2 = \abs{y}^2 > 0$. Hence $U$ is Fr\'echet differentiable at $y$. Finally, $d(y) = 0$ gives $U(y) = N_1(y) = \abs{y}$ for all $y \in Y$.
\end{proof}

For each $n \ge 1$, define $\varphi_n : [0, \infty) \to [0, \infty)$ by
\[
    \varphi_n(t) = \delta_n^{-2} \max(t - 1, 0)^2.
\]
Each $\varphi_n$ is $C^1$, convex, and non-decreasing on $[0, \infty)$, vanishes identically on $[0, 1]$, is strictly increasing on $[1, \infty)$ with $\varphi_n'(t) = 2\delta_n^{-2}(t-1) > 0$ for $t > 1$, and satisfies $\varphi_n(1 + \delta_n) = 1$.

Define
\[
    B = \left\{ x \in X : \sum_{n=1}^{\infty} \varphi_n\big(f_n(x)\big) \le 1 \right\},
\]
and let $N$ be the Minkowski functional of $B$:
\[
    N(x) = \inf \{ \lambda > 0 : x \in \lambda B \} \qquad (x \in X).
\]

\begin{proposition}\label{prop:N-on-Y}
The Minkowski functional $N$ is an equivalent norm on $X$ with closed unit ball $B$, satisfying
\begin{equation}\label{eq:N-bounds}
    \frac{f_n}{1 + \delta_n} \le N \le U \quad \text{for all } n \ge 1.
\end{equation}
Moreover, $N(y) = \abs{y}$ for all $y \in Y$, and $N$ is Fr\'echet differentiable at every point of $Y \setminus \{0\}$.
\end{proposition}

\begin{proof}
Since each $f_n$ is convex and symmetric and each $\varphi_n$ is convex and non-decreasing on $[0, \infty)$, the function $\Phi(x) = \sum_{n=1}^\infty \varphi_n(f_n(x)) \in [0, \infty]$ is convex and symmetric. Moreover, $\Phi$ is lower semicontinuous as a supremum of continuous finite partial sums. Thus $B = \{ x \in X : \Phi(x) \le 1 \}$ is closed, convex, and symmetric.

If $U(x) \le 1$, then $f_n(x) \le U(x) \le 1$ for every $n \ge 1$ by \cref{lem:approx-norms}\,(1), so $\varphi_n(f_n(x)) = 0$ for all $n$ and hence $x \in B$. Conversely, if $x \in B$, then $\varphi_n(f_n(x)) \le 1 = \varphi_n(1 + \delta_n)$ for every $n \ge 1$; since $\varphi_n$ is strictly increasing on $[1, \infty)$, this implies $f_n(x) \le 1 + \delta_n$ for all $n \ge 1$. Passing to Minkowski functionals gives~\eqref{eq:N-bounds}. Because $f_1$ and $U$ are equivalent norms on $X$, $N$ is an equivalent norm on $X$, and since $B$ is closed, $B = \{ x \in X : N(x) \le 1 \}$.

For $y \in Y$, we have $d(y) = 0$, so $f_n(y) = h_n(y)$ and $U(y) = \abs{y}$. Combining~\eqref{eq:hn-bounds} with~\eqref{eq:N-bounds} yields
\[
    \frac{\abs{y}}{(1 + \delta_n)^2} \le \frac{f_n(y)}{1 + \delta_n} \le N(y) \le U(y) = \abs{y} \quad \text{for all } n \ge 1.
\]
Letting $n \to \infty$ (as $\delta_n = 4^{-n} \to 0$) gives $N(y) = \abs{y}$.

Finally, let $y \in Y \setminus \{0\}$. Since $N$ is convex and continuous, $N \le U$, $N(y) = U(y)$, and $U$ is Fr\'echet differentiable at $y$ by \cref{lem:approx-norms}\,(2), \cref{lem:convex-sandwich}\,(2) implies that $N$ is Fr\'echet differentiable at $y$.
\end{proof}

\begin{proposition}\label{prop:N-off-Y}
The norm $N$ is $C^1$ on $X \setminus Y$.
\end{proposition}

\begin{proof}
Fix $x_0 \in X \setminus Y$. We divide the proof into three steps.

\par\medskip\noindent\textbf{Step 1: A uniform lower bound for $N^2 - f_n^2$.}
Using the elementary convex inequalities $(1+\delta)^{-4} \ge 1 - 4\delta$ and $(1+\delta)^{-2} \ge 1 - 2\delta$ for $\delta > 0$, together with $c_m = 1 + 2^{-m} \le 2$, we apply~\eqref{eq:N-bounds} (with index $m$) and~\eqref{eq:hn-bounds} to obtain, for all $m, n \ge 1$,
\begin{align*}
    N^2 - f_n^2
    &\ge \frac{f_m^2}{(1 + \delta_m)^2} - (h_n^2 + c_n d^2) && \text{(by \eqref{eq:N-bounds})} \\
    &= \frac{h_m^2 + c_m d^2}{(1 + \delta_m)^2} - h_n^2 - c_n d^2 \\
    &\ge \frac{N_1^2}{(1 + \delta_m)^4} + \frac{c_m d^2}{(1 + \delta_m)^2} - N_1^2 - c_n d^2 && \text{(by \eqref{eq:hn-bounds})} \\
    &\ge (1 - 4\delta_m) N_1^2 + (c_m - 4\delta_m) d^2 - N_1^2 - c_n d^2 \\
    &= (2^{-m} - 2^{-n} - 4 \cdot 4^{-m}) d^2 - 4 \cdot 4^{-m} N_1^2 \\
    &= 2^{-m}\Big[ (1 - 2^{m-n}) d^2 - 4 \cdot 2^{-m} (d^2 + N_1^2) \Big].
\end{align*}

\par\medskip\noindent\textbf{Step 2: Local truncation of the defining series.}
Since $x_0 \in X \setminus Y$, we have $d(x_0) > 0$. Choose an integer $m \ge 1$ large enough that
\[
    4 \cdot 2^{-m}\big(d(x_0)^2 + N_1(x_0)^2\big) < \frac{1}{4} d(x_0)^2.
\]
By continuity of $d$ and $N_1$, there exists an open neighbourhood $V \subset X \setminus Y$ of $x_0$ on which
\[
    4 \cdot 2^{-m}(d^2 + N_1^2) \le \frac{1}{4} d^2 \quad \text{and} \quad d^2 \ge \frac{1}{2} d(x_0)^2.
\]
For every $n > m$, we have $1 - 2^{m-n} \ge \frac{1}{2}$. Hence, for all $x \in V$ and $n > m$, Step~1 gives
\[
    N(x)^2 - f_n(x)^2 \ge 2^{-m}\left(\frac{1}{2} d(x)^2 - \frac{1}{4} d(x)^2\right) = 2^{-m-2} d(x)^2 \ge 2^{-m-3} d(x_0)^2.
\]
Setting $\eta = 2^{-m-3} d(x_0)^2 > 0$, we obtain
\begin{equation}\label{eq:fn-gap}
    f_n(x)^2 \le N(x)^2 - \eta \qquad (x \in V, \; n > m).
\end{equation}

Now define
\[
    W = \big\{ (x, \lambda) \in V \times (0, \infty) : \lambda^2 > N(x)^2 - \eta \big\}.
\]
Since $N$ is continuous and $\eta > 0$, $W$ is an open subset of $X \times \R$ containing $(x, N(x))$ for every $x \in V$. By~\eqref{eq:fn-gap}, for any $(x, \lambda) \in W$ and any $n > m$ we have $f_n(x)/\lambda < 1$, whence $\varphi_n(f_n(x)/\lambda) = 0$. Therefore, on $W$,
\[
    \sum_{n=1}^{\infty} \varphi_n\left(\frac{f_n(x)}{\lambda}\right)
    = g(x, \lambda)
    := \sum_{n=1}^{m} \varphi_n\left(\frac{f_n(x)}{\lambda}\right).
\]
Because each $f_n$ is $C^1$ and strictly positive on $V \subset X \setminus \{0\}$ (\cref{lem:approx-norms}\,(1)) and each $\varphi_n$ is $C^1$, the finite sum $g$ is $C^1$ on $W$.

\par\medskip\noindent\textbf{Step 3: Application of the implicit function theorem.}
For every $x \in V$, we have $N(x/N(x)) = 1$, so $x/N(x) \in B$ by \cref{prop:N-on-Y} and thus $g(x, N(x)) \le 1$. Strict inequality is impossible: if $g(x, N(x)) < 1$, then by continuity of $g$ on the open set $W$ there would exist $\lambda \in (0, N(x))$ with $(x, \lambda) \in W$ and $g(x, \lambda) < 1$, implying $x/\lambda \in B$ and hence $N(x) \le \lambda$, a contradiction. Thus
\[
    g(x, N(x)) = 1 \quad \text{for all } x \in V.
\]

In particular, at $(x_0, N(x_0))$, at least one term $\varphi_n(f_n(x_0)/N(x_0))$ ($1 \le n \le m$) must be strictly positive, so $f_n(x_0)/N(x_0) > 1$ and $\varphi_n'(f_n(x_0)/N(x_0)) > 0$ for that index $n$. Since $\varphi_k' \ge 0$ and $f_k(x_0) > 0$ for all $k$, differentiating $g$ with respect to $\lambda$ gives
\[
    \partial_\lambda g(x_0, N(x_0)) = -\sum_{n=1}^{m} \varphi_n'\left(\frac{f_n(x_0)}{N(x_0)}\right) \frac{f_n(x_0)}{N(x_0)^2} < 0.
\]
By the implicit function theorem in Banach spaces and the continuity of $N$, there exists an open neighbourhood of $x_0$ on which $N$ coincides with the unique $C^1$ solution $\lambda = \psi(x)$ to $g(x, \lambda) = 1$ near $(x_0, N(x_0))$. Hence $N$ is $C^1$ near $x_0$. Since $x_0 \in X \setminus Y$ was arbitrary, $N$ is $C^1$ on $X \setminus Y$.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
By \cref{prop:N-on-Y}, $N$ is an equivalent norm on $X$ extending $\abs{\cdot}$ on $Y$ that is Fr\'echet differentiable at every point of $Y \setminus \{0\}$. By \cref{prop:N-off-Y}, $N$ is $C^1$ (and hence Fr\'echet differentiable) on $X \setminus Y$. Thus $N$ is Fr\'echet differentiable at every point of $X \setminus \{0\}$.
\end{proof}

\section{Remarks}\label{sec:remarks}

\begin{remark}[Dual formulation]\label{rem:dual}
For reflexive $X$, \cref{thm:main} admits an equivalent dual formulation. Let $Q : X^* \to X^*/Y^\perp = Y^*$ be the quotient map, and recall that for reflexive spaces a norm is Fr\'echet differentiable if and only if its dual norm is rotund with the Kadec--Klee property. The theorem therefore asserts that if $\abs{\cdot}_{Y^*}$ is an equivalent rotund Kadec--Klee norm on $Y^*$, then there exists an equivalent rotund Kadec--Klee norm on $X^*$ whose quotient norm on $Y^*$ is exactly $\abs{\cdot}_{Y^*}$.

Geometrically, Step~1 selects in advance what will be the minimal-norm lifts $\sigma(f)$ for $f \in S_{Y^*}$. The closed convex hull $C = \overline{\conv}\,\sigma(S_{Y^*})$ has $\sigma(f)$ as its unique point over each $f \in S_{Y^*}$: by reflexivity of $Y$, $f = J(y)$ for some $y \in S_Y$; since $\abs{\cdot}$ is Fr\'echet differentiable at $y$, $y$ strongly exposes $f$ in $B_{Y^*}$; and $\sigma$ is norm-continuous. Steps~2--4 enlarge $C$ to a rotund Kadec--Klee unit ball without adding any points over $S_{Y^*}$.
\end{remark}

\begin{remark}[Why the known obstructions do not apply]\label{rem:obstructions}
Zizler~\cite{Ziz89} showed that for certain Hilbertian subspaces $Y \subset L_p$, the Hilbertian norm admits no extension $\varphi$ that is Fr\'echet smooth on $S_Y$ with locally Lipschitz derivative $y \mapsto \varphi'(y) \in X^*$ on $S_Y$ (see also~\cite{AFK10}). In our construction, $N'|_{S_Y} = \sigma \circ J$ is only norm-continuous, because Bartle--Graves liftings are in general not Lipschitz. Thus \cref{thm:main} is fully consistent with Zizler's result, and shows that in such examples the derivative of a smooth norm extension cannot be made locally Lipschitz along $S_Y$.

Similarly, Zizler's example~\cite{Ziz89} of a G\^ateaux smooth norm on a subspace of $C[0,1]$ admitting no G\^ateaux smooth extension does not conflict with \cref{thm:main}: for a G\^ateaux differentiable norm, \v{S}mulyan's test yields only weak$^*$ convergence $Jv_h \rightharpoonup^* Jy$, which the norm-continuous map $\sigma$ need not preserve, so \cref{lem:p-frechet} fails.
\end{remark}

\begin{remark}[Extensions with LUR dual norm]\label{rem:lur-dual}
One may ask whether $\abs{\cdot}$ can be extended to a norm $N$ on $X$ whose dual norm $N^*$ is LUR. For reflexive $X$, a necessary condition is that $\abs{\cdot}_{Y^*}$ itself be LUR. Indeed, if $N^*$ is LUR and $f, f_k \in S_{Y^*}$ satisfy $\abs{f + f_k}_{Y^*} \to 2$, take lifts $F, F_k \in X^*$ with $N^*(F) = N^*(F_k) = 1$; then $N^*(F + F_k) \ge \abs{f + f_k}_{Y^*} \to 2$, so $F_k \to F$ and hence $f_k \to f$ in norm. \cref{thm:main} does not address whether this necessary condition is also sufficient.
\end{remark}

\begin{remark}[Complex scalars]\label{rem:complex}
\cref{thm:main} and \cref{cor:reflexive-separable} remain valid over $\C$. Indeed, let $\T = \{ \lambda \in \C : \abs{\lambda} = 1 \}$ carry normalized Haar measure $d\lambda$. Replacing $\sigma$ by the Bochner integral
\[
    \sigma(f) = \int_{\T} \bar{\lambda}\, \tau(\lambda f)\, d\lambda \qquad (f \in Y^*),
\]
replacing $\pair{\sigma(Jv)}{x}$ by $\operatorname{Re}\pair{\sigma(Jv)}{x}$ in the definition of $p(x)$ (noting that $J(\mu v) = \bar{\mu} J(v)$ and $\sigma(\mu f) = \mu \sigma(f)$ for $\mu \in \T$, so $p(\mu x) = p(x)$), and replacing $\abs{\cdot}_*$ by
\[
    \left(\int_{\T} \abs{\lambda f}_*^2\, d\lambda\right)^{1/2}
\]
(which is again a dual LUR norm), all norms and seminorms constructed in the proof are complex norms and seminorms, and the rest of the argument carries over verbatim.
\end{remark}

\begin{remark}[Role of the dual LUR hypothesis]\label{rem:hypotheses}
The hypothesis that $X^*$ admits an equivalent dual LUR norm is used only to obtain:
\begin{enumerate}
    \item[\textup{(i)}] equivalent Fr\'echet differentiable norms $h_n$ on $X$ approximating $N_1$ in the sense of~\eqref{eq:hn-bounds}, and
    \item[\textup{(ii)}] an equivalent Fr\'echet differentiable norm on $X/Y$.
\end{enumerate}
\cref{thm:main} therefore remains true whenever~(i) and~(ii) are available. Note that taking $Y = \{0\}$ shows that the existence of some equivalent Fr\'echet differentiable norm on $X$ is necessary.
\end{remark}

\subsection*{Acknowledgements}
The proof of \cref{thm:main}, including the construction of the extension were produced with the help of Claude Opus~5.6, an AI model developed by Anthropic, in response to the author's query.

\end{document}